\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Logarithmic Symbol Loss for Random Linear Hashing},pdfauthor={Guy Zyskind},
 pdfsubject={Information theory and randomness extraction}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\numberwithin{equation}{section}
\title{\bfseries\fontsize{17}{20}\selectfont Logarithmic Symbol Loss\\[2pt]for Random Linear Hashing}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
How many symbols of order-$p$ R\'enyi entropy must a source give up when it is hashed by a random linear map? Pathegama and Barg gave a sufficient loss linear in $p$ and asked whether the dependence could be sublinear. For every fixed prime power $q$ and fixed positive error, we prove that the optimal worst-case loss is $\log_q p+O(1)$ symbols. The source is arbitrary and independent of the uniform full-rank map. The error is the expected normalized $p$-norm of the output density minus one, with the norm taken before averaging over maps.

We bound the norm by maxima on random affine subspaces of mean dimension at most $2p$. This turns a discrepancy estimate for sets into a dimension-independent bound. A separate estimate controls the few large point masses. Over the binary field the optimal loss is $\log_2(p/\varepsilon)+O(1)$ uniformly for $0<\varepsilon\le 1/4$. For 512-bit inputs with at least 256 bits of order-128 entropy, the largest output length guaranteed at error $0.01$ is 243 bits.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed a search for open problems in privacy and information
theory. He asked how recent results could resolve older questions, selected
this problem for further development and requested a comparison of the new
argument with the closest prior results.

OpenAI's Codex (GPT-6) identified the question of Pathegama and Barg through
CryptoFrontierAtlas. It proposed sampling affine subspaces to control the
moment norm and treating the large point masses separately. It developed
the proofs, derived the finite binary example, drafted the manuscript and
wrote the Lean formalizations and numerical checks. A human checked and
understood parts of the argument. Appendix~\ref{sec:lean}
describes the scope of verification.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

How many $q$-ary symbols can a random linear map extract from a source
of given R\'enyi entropy? The answer depends on how we measure the error.
We study the criterion of Pathegama and Barg~\cite{PB}. At integer order
$p\ge 2$, they showed that a loss of $p+\log_q(1/\eps)$ symbols suffices
for error $\eps$. They asked in Remark~4 whether one could replace the
linear dependence on $p$ by a sublinear one. We show that the coefficient
of $\log_q p$ in the optimal loss is one, at every fixed field size and
fixed error.

Let $q$ be a prime power and $1\le m\le n$. Fix a probability distribution
$P$ on $\F_q^n$ and draw $Z$ from $P$. Independently choose a uniform
surjective linear map $H:\F_q^n\to\F_q^m$. Its kernel is a uniform
$(n-m)$-dimensional subspace. Any two maps with the same kernel differ
only by a relabeling of the outputs. Write $N=q^m$ and define
\[
 H_p(Z)=\frac{\log_q\sum_x P(x)^p}{1-p},\qquad
 L_H(y)=N\sum_{x:Hx=y}P(x),\qquad
 \norm{f}_p=\left(N^{-1}\sum_y |f(y)|^p\right)^{1/p}.
\]
The mean of $L_H$ is one. Our error criterion is
\begin{equation}\label{eq:error}
 \Delta_p(P)=\E_H\big[\norm{L_H}_p-1\big].
\end{equation}
The output norm is evaluated for the selected map. The expectation
is then taken over maps. We assume no side information.

Call $g$ sufficient if $\Delta_p(P)\le\eps$ whenever $H_p(Z)-m\ge g$,
uniformly over all $n,m,P$. Let $\ell_q(p,\eps)$ be the infimum of
sufficient nonnegative real gaps. The output length remains an integer.

\begin{theorem}\label{thm:main}
For every prime power $q$, integer $p\ge2$ and $0<\eps\le1$,
\[
 \log_q\frac{p}{3((1+\eps)^4-1)}
 \ \le\ \ell_q(p,\eps)\
 \le\ \log_q p+2\log_q(40000q^3/\eps).
\]
The upper endpoint is sufficient even for $\E_H\norm{L_H-1}_p\le\eps$.
For $q=2$ and $0<\eps\le1/4$, the gap $\log_2(4p/\eps)$ suffices
for~\eqref{eq:error}.
\end{theorem}

In particular $\ell_q(p,\eps)=\log_q p+O_{q,\eps}(1)$ for fixed
$q,\eps>0$. The lower bound applies also for $\eps>1$.
For binary hashing we obtain $\ell_2(p,\eps)=\log_2(p/\eps)+O(1)$
with an absolute additive constant throughout $0<\eps\le1/4$.

\begin{theorem}\label{thm:finite}
For $q=2$, $p=128$ and $\eps=0.01$, the smallest sufficient
\emph{integer} gap is 13 bits. Already for $n=512$ and
$H_{128}(Z)\ge256$ bits the largest universally guaranteed output length
is 243 bits.
\end{theorem}

At these parameters the sufficient condition in~\cite[Theorem~3]{PB}
gives 121 output bits. Our example concerns the number of symbols
certified by a proof. Keeping more output coordinates costs more work
if one multiplies by a dense matrix. The hash family is unchanged.

\subsection{Why the order of the averages matters}

Pathegama and Barg bound a joint power moment and take its $p$-th root.
To see why that approach can lose many symbols, let $Z$ be uniform on a
fixed $(m+g)$-dimensional linear subspace, for an integer $g\ge0$. Begin
with an unrestricted uniform $m$ by $n$ matrix. It vanishes on this
subspace with probability $q^{-m(m+g)}$. Conditional on vanishing there,
the remaining $n-m-g$ columns in adapted coordinates are independent
and uniform. For $n\ge2m+g+1$ the probability that these columns span
$\F_q^m$ is at least $1/2$, by a union bound over nonzero linear
functionals. Hence even after conditioning the original matrix on full
rank, the probability of a constant output is at least
$q^{-m(m+g)}/2$. On that event $\norm{L_H}_p^p=N^{p-1}$. Thus
\[
  \big(\E_H\norm{L_H}_p^p\big)^{1/p}
  \ge 2^{-1/p}q^{m(p-1-m-g)/p}.
\]
Taking $m=\lfloor p/2\rfloor$ shows that no sublinear gap suffices for
this stronger quantity to stay bounded as $p$ grows. We will use joint
moments only for a small part of the source.

\subsection{Proof idea and related work}

For a set $S$, the output density is proportional to the number of
points of $S$ in each fiber. A bound on the maximum discrepancy of
all $q^m$ fibers typically depends on $m$. We instead look at the
maximum on a random affine subspace of the output. A geometric
distribution on the dimension, of mean at most $2p$, makes the expected
maximum control the $p$-norm. The preimage of a random affine subspace
has a useful conditional law. Inside it we again have a uniform linear
hash, now with fewer output coordinates.

We apply this observation to the surjection estimate of
Lund~\cite[Theorem~1.5]{Lund}. Its large-deviation range, based on a
Furstenberg bound of Kumar and Mon~\cite[Corollary~2.17]{KM}, lets us
integrate the tail. We then split the source at a threshold determined
by $H_p$. Level sets handle the bounded weights. For the few larger
weights we count the ways that points in a single fiber can span a
low-dimensional affine space.

The binary proof uses the log potential of Kumar~\cite[Theorem~7]{Kumar},
which builds on the potential method of Jaber, Kumar and
Zuckerman~\cite{JKZ}. Kumar addresses the maximum-load question
in~\cite[Remark~6]{PB}. We extend the potential argument to bounded
weights and combine it with a second-order estimate for the contribution
of large weights. This also yields a short direct proof of the 243-bit
guarantee.

Doron et al.~\cite[Theorem~2.4]{DLM} control the translates of a
nonnegative function in terms of its largest value and the ambient
dimension. We seek a bound in terms of $H_p$ alone. Higher-order
universality~\cite{PBk} gives another way of controlling output
moments. Linear maps do not in general satisfy the required collision
bounds. For example, over $\F_2$ the four points $0,x,y,x+y$, with
$x,y$ independent, collide with probability tending to $N^{-2}$ for
fixed $m$ as $n$ grows. This exceeds the $N^{-3}$ bound required
for four-way collisions. The Poisson occupancy comparison
used below for a lower bound concerns independently chosen input points.
The distribution of occupancies for a fixed binary point set can
depend on its additive structure~\cite{BenDaniel}.

\section{From fiber discrepancies to moment norms}\label{sec:sets}

For a set $S$ let $C_S(y)=|S\cap H^{-1}(y)|$. In this section the
input and output dimensions may vary. The norm always uses the uniform
probability measure on the relevant output space.

\begin{lemma}\label{lem:max}
Let $S\subseteq\F_q^d$ and let $H:\F_q^d\to\F_q^b$ be a uniform
surjection, $1\le b\le d$. Put $\mu=|S|/q^b$. Then
\[
 \E_H\max_y |C_S(y)-\mu|
 \le 4608 q^2 b+336 q\sqrt{b\mu}.
\]
\end{lemma}
\begin{proof}
We may assume $\mu>0$. Choose the smallest positive integer $a$ with
$q^{a-1}\ge16(b+a)$, and set $R=q^a$. We have $2\le a\le b+8$
because $2^{b+7}\ge16(2b+8)$ for $b\ge1$. Minimality gives
$R<16q^2(b+a-1)\le144q^2b$. If $d\le b+a$ each fiber has at most
$R$ points and the conclusion follows.

Suppose $d>b+a$ and write $M=\max_y|C_S(y)-\mu|$. For
$t\ge T=\max\{32R,\sqrt{192R\mu}\}$ use the parameters
\[
  \tau=t/\mu,\qquad E=\mu/R,\qquad
  \gamma=1-\frac{8(1+\tau)}{\tau^2 E}
         =1-\frac{8R(\mu+t)}{t^2}.
\]
Then $\gamma\ge1/2$ and $\gamma q^{a-1}\ge8(b+a)$. The second bound
in~\cite[Eq.~(1.8)]{Lund} gives
\[
 \Prob(M>t)\le\frac8{\tau^2 E}\frac4\gamma
       \exp\left(\frac{8(b+a)}{\gamma q^{a-1}}\right)
       \le \frac{64eR\mu}{t^2}.
\]
The surjection statement allows every $\tau>0$, which is needed when
$t>\mu$. Integrating the tail, and using $64e<192$, gives
\[
 \E M\le T+\frac{192R\mu}{T}\le32R+28\sqrt{R\mu}.
\]
The bound on $R$ proves the lemma.
\end{proof}

\begin{lemma}\label{lem:sample}
Let $Y=\F_q^m$, $p\ge2$, and choose $J$ in $\{1,\ldots,m\}$ with
$\Prob(J\ge b)=q^{-(b-1)/p}$ for $1\le b\le m$. Conditional on $J=b$,
let $B$ be a uniform affine $b$-flat of $Y$. For every $f:Y\to[0,\infty)$,
\[
 \norm{f}_p\le 2\E_B\max_{y\in B} f(y),
 \qquad \E J\le2p .
\]
\end{lemma}
\begin{proof}
A nonempty subset $T$ of density $\rho$ has expected intersection size
$q^b\rho$ with a uniform $b$-flat. The variance of the size is at most
its mean. Indeed, the probability of including a point is $q^b/N$ and
the conditional probability of including a second distinct point is
$(q^b-1)/(N-1)\le q^b/N$, by affine symmetry.

Choose the first $k\ge1$ with $q^k\rho\ge1$. For every $b\ge k$,
Cauchy--Schwarz applied to the intersection size gives probability at
least $1/2$ of hitting $T$. Since $q^{k-1}\rho\le1$,
\[
 2\Prob(B\cap T\ne\varnothing)\ge q^{-(k-1)/p}\ge\rho^{1/p}.
\]
This proves the first assertion for indicators, including the trivial
empty case. Express $f$ as a sum of nonnegative multiples of nested
upper-level indicators. The triangle inequality applies to the norm,
and the maxima of the indicators on $B$ are all attained at a point
maximizing $f$ there. Finally,
$\E J\le(1-q^{-1/p})^{-1}\le1+p/\ln q\le2p$.
\end{proof}

\begin{proposition}\label{prop:count}
For $S\subseteq\F_q^n$, a uniform surjection $H$ to $\F_q^m$, and
$\mu=|S|/N$,
\[
 \E_H\norm{C_S-\mu}_p\le18432q^2p+1024q\sqrt{p\mu}.
\]
\end{proposition}
\begin{proof}
Independently sample $B$ as in Lemma~\ref{lem:sample}. Fix $J=b$ and
put $W=H^{-1}(B)$. Then $W$ is a uniform affine $(n-m+b)$-flat. Given
$W$, the kernel of $H$ is a uniform codimension-$b$ subspace of its
direction.

To verify these assertions, first fix a kernel $C$. For any map with
this kernel the preimage operation bijects the affine $b$-flats in the
output with the $(n-m+b)$-flats whose direction contains $C$. Hence
all eligible pairs $(C,W)$ have equal probability. The number of possible
$C$ is the same for each $W$, proving both assertions. Translating $W$
to its direction and choosing coordinates on $B$ only relabels the
fibers. We can therefore apply Lemma~\ref{lem:max} to $S\cap W$ given
$W$.

Let $\mu_W=|S\cap W|/q^b$. The two-point calculation in
Lemma~\ref{lem:sample}, applied in the input space, gives
$\E\mu_W=\mu$ and $\Var\mu_W\le\mu/q^b$. By the triangle inequality
and concavity of the square root,
\[
 \E_{H,B}\left[\max_{y\in B}|C_S(y)-\mu|\,\middle|\,J=b\right]
 \le 4608q^2 b+336q\sqrt{b\mu}+\sqrt{\mu/q^b}.
\]
Apply Lemma~\ref{lem:sample} to $|C_S-\mu|$ for each fixed $H$.
Average the last display over $J$ and use
$\E\sqrt J\le\sqrt{2p}$. This gives the claimed constants.
\end{proof}

Only the proof samples an affine flat. The extractor still applies
one linear map. The crucial point is that the cost of the maximum in
Lemma~\ref{lem:max} now depends on the sampled dimension and hence,
after averaging, on $p$.

\section{Passing from sets to arbitrary distributions}\label{sec:weights}

Normalize the input weights and entropy deficit by
\[
 v_x=NP(x),\qquad h=q^{m-H_p(Z)},\qquad D=h^{1-1/p}.
\]
Thus $\sum_xv_x=N$ and $\sum_xv_x^p=ND^p=Nh^{p-1}$.
Let $A=\{x:v_x>qD\}$. The moment identity gives $|A|\le Nq^{-p}$.
Write $L_H=U+V$, where $U$ sums the weights in $A$ and $V$ sums the
remaining weights in each fiber. A bar denotes the uniform mean over
output bins, so $\bar U+\bar V=1$. Both means are deterministic.

\begin{lemma}\label{lem:sparse}
For a set $A$ of size $s$ and any fixed point $x$, put
$K_H(x)=|\{z\in A:Hz=Hx\}|$. For every positive integer $r$,
\[
 \E_H K_H(x)^r\le \big(1+(s/N)q^{r-1}\big)^r .
\]
For the set of large weights defined above,
\begin{equation}\label{eq:heavy}
 \E_H\norm{U}_p^p\le D^p(1+q^{-2})^{p-1},
 \qquad
 \big(\E_H\norm{U-\bar U}_p^2\big)^{1/2}\le (1+q^{-2})D .
\end{equation}
\end{lemma}
\begin{proof}
Expand $K_H(x)^r$ into ordered lists $z_1,\ldots,z_r$ of points
in $A$. If the differences $z_i-x$ span a $j$-space, all must belong
to the kernel. For $j\le n-m$ the probability is
\[
 \prod_{i=0}^{j-1}\frac{q^{n-m}-q^i}{q^n-q^i}\le N^{-j}
\]
by counting ordered independent frames. For $j>n-m$ it is zero.
Choose $j$ positions for a basis and fill them in at most $s^j$ ways.
The remaining positions have at most $q^j$ choices each. Consequently
\[
 \E_H K_H(x)^r
 \le\sum_{j=0}^r\binom rj (s/N)^j q^{j(r-j)}
 \le \big(1+(s/N)q^{r-1}\big)^r .
\]
When $s\le Nq^{-p}$ and $r=p-1$ this is at most $(1+q^{-2})^{p-1}$.
Convexity within each fiber gives
\[
 \E_H\norm U_p^p\le N^{-1}\sum_{x\in A} v_x^p\E_H K_H(x)^{p-1},
\]
proving the first bound in~\eqref{eq:heavy}.

For $z,a\ge0$ and $p\ge2$,
$|z-a|^p\le z^p-a^p-pa^{p-1}(z-a)$.
Indeed the difference of the right and left sides decreases up to $a$
and increases thereafter, by superadditivity of the power $p-1$ on
nonnegative arguments. Average with $a=\bar U$ to get
$\norm{U-\bar U}_p\le\norm U_p$. Monotonicity of probability norms
over maps proves the second bound.
\end{proof}

\begin{proof}[Proof of the general upper bound in Theorem~\ref{thm:main}]
Suppose first that $p\ge3$. For $0<t<qD$ let
$S_t=\{x:t<v_x\le qD\}$ and $\mu_t=|S_t|/N$. The first and $p$-th
moments of the weights give $\mu_t\le\min\{1/t,h^{p-1}/t^p\}$. Hence
\begin{align*}
 \int_0^{qD}\sqrt{\mu_t}\,dt
 &\le \int_0^h t^{-1/2}\,dt+
       h^{(p-1)/2}\int_h^\infty t^{-p/2}\,dt\\
 &=\left(2+\frac{2}{p-2}\right)\sqrt h\le4\sqrt h .
\end{align*}
The contribution $V-\bar V$ is the integral of $C_{S_t}-\mu_t$.
These are step functions with finitely many values. Integrating
Proposition~\ref{prop:count} and adding~\eqref{eq:heavy} yields
\[
 \E_H\norm{L_H-1}_p
 \le 18432q^3pD+4096q\sqrt{ph}+(1+q^{-2})D .
\]
For $ph\le1$ we have $pD=p^{1/p}(ph)^{1-1/p}\le2\sqrt{ph}$.
For $p=2$ a direct expansion suffices, since any two distinct points
collide with probability at most $1/N$. It gives
$\E_H\norm{L_H-1}_2^2\le N\sum_xP(x)^2=h$.
In both cases
\begin{equation}\label{eq:all}
 \Delta_p(P)\le\E_H\norm{L_H-1}_p\le40000q^3\sqrt{ph}
 \qquad (ph\le1).
\end{equation}
Substituting the stated sufficient gap proves the claim.
\end{proof}

\pa{The maximum bucket}
One can also apply Lemma~\ref{lem:max} directly to the level sets
of all the weights. With $u=N\max_xP(x)$ this gives
\[
 \E_H\norm{L_H-1}_\infty\le
 4608q^2 m u+336q\sqrt{m u}.
\]
Indeed the level-set means integrate to one over $[0,u]$, so their
square roots integrate to at most $\sqrt u$. Thus the expected
maximum relative discrepancy tends to zero over each fixed field
whenever $H_\infty(Z)-m-\log_q m\to+\infty$, where
$H_\infty(Z)=-\log_q\max_xP(x)$. This conclusion uses a bound on the
largest weight. For finite orders, the separation in
Lemma~\ref{lem:sparse} avoids such a hypothesis.

\section{The sharper binary estimate}\label{sec:binary}

Here $q=2$. We first control the output of a bounded collection of
weights. The key fact is that every extension of a binary subspace by
one dimension merges cosets in pairs. The following is the weighted
form of Kumar's log-potential argument~\cite[Lemma~2 and Theorem~7]{Kumar}.
All logarithms of potentials are natural.

\begin{lemma}\label{lem:binary}
Let $w_x\ge0$, $V(y)=\sum_{x:Hx=y} w_x$ and $t>0$. Then
\begin{equation}\label{eq:mgf}
 \E_H\ln\E_y e^{t V(y)}
 \le N^{-1}\sum_x(e^{tw_x}-1).
\end{equation}
If $\bar V\le1$ and $w_x\le b$ for every $x$, then
\begin{equation}\label{eq:light}
 \E_H\big(\norm{V+1-\bar V}_p-1\big)
 \le \frac{p}{2N}e^{pb}\sum_x w_x^2.
\end{equation}
\end{lemma}
\begin{proof}
Start with the zero subspace and choose a uniform vector outside the
current span at each of $n-m$ steps. Every ordered independent
$(n-m)$-tuple has the same probability, and every subspace of that
dimension has the same number of ordered bases. Thus the final span
is a uniform kernel.

On the current quotient let $f(x)$ be the exponential of $t$ times
the sum of the weights in coset $x$. Write $\Phi$ for its average.
The next vector projects to a uniform nonzero element $u$ of the
quotient. After adjoining it, the new average is $\E_x f(x)f(x+u)$,
since each pair occurs twice in the old quotient. Averaging also over
the zero shift would give $\Phi^2$, while the zero shift contributes
$\E_x f(x)^2\ge\Phi^2$. Hence the conditional mean of the new average
is at most $\Phi^2$. Concavity of $\ln$ bounds its expected logarithm
by $2\ln\Phi$. Iterating gives
\[
 \E_H\ln\E_y e^{tV(y)}
 \le 2^{n-m}\ln\!\left(2^{-n}\sum_x e^{tw_x}\right)
 \le N^{-1}\sum_x (e^{tw_x}-1).
\]

For any nonnegative $X$ of mean one, let $s=\norm X_p\ge1$.
The inequality $u\le e^{u-1}$ gives
$e^{p(X-s)}\ge((X/s)^p)^s$. The latter has expectation at least one
by convexity, since $\E (X/s)^p=1$. It follows that
$p\norm X_p\le\ln\E e^{pX}$. Apply this inequality to $V+1-\bar V$
for each map, use~\eqref{eq:mgf}, and subtract the mean term. The
result is bounded by
\[
 \frac1{pN}\sum_x(e^{p w_x}-1-p w_x)
 \le \frac p{2N}e^{pb}\sum_x w_x^2 ,
\]
using the exponential remainder on $[0,pb]$.
\end{proof}

\pa{Direct upper bound at 243 bits}
Suppose $H_{128}(Z)\ge256$ bits and $m=243$. Then
$\max_x P(x)^{128}\le\sum_xP(x)^{128}\le 2^{-127\cdot256}$, so
$v_x\le2^{-11}$. Moreover $N^{-1}\sum_x v_x^2=N\sum_xP(x)^2
\le2^{-13}$ by $H_2(Z)\ge H_{128}(Z)$. Apply~\eqref{eq:light}
to all the weights to obtain
\begin{equation}\label{eq:243}
 \Delta_{128}(P)\le \frac{128}{2}\,2^{-13}e^{1/16}
 \le\frac1{128}\frac{16}{15}=\frac1{120}.
\end{equation}
The bound on the largest weight here uses the output length as well
as the entropy gap. To obtain a guarantee for arbitrarily long outputs
we must also control the weights exceeding $2D$.

\begin{proposition}\label{prop:binary}
For $q=2$, arbitrary $P$ and every integer $p\ge2$,
\begin{equation}\label{eq:sharp}
 \Delta_p(P)\le\frac{ph}{2}
 \left(e^{pD}+\frac54 h^{1/2-1/p}\right)^2 .
\end{equation}
\end{proposition}
\begin{proof}
Use the split of Section~\ref{sec:weights}. Let $X_0=V+\bar U$.
Since $N^{-1}\sum_x v_x^2\le h$ by monotonicity of R\'enyi entropy,
Lemma~\ref{lem:binary} with $b=2D$ gives
$\E_H(\norm{X_0}_p-1)\le ph e^{2pD}/2$.

For each map put $d=U-\bar U$, $X_t=X_0+td$ and
$F(t)=\norm{X_t}_p-1$ for real $t$. The mean stays one, so $F(t)\ge0$.
The norm never vanishes. Twice differentiating the finite sum and
dropping a nonpositive square gives
\[
 F''(t)\le (p-1)\norm{X_t}_p^{1-p}\E_y |X_t|^{p-2}d^2
 \le(p-1)\norm d_p^2=:K .
\]
The last step uses H\"older's inequality and $\norm{X_t}_p\ge1$.
For $p=2$ the expectation in the middle expression means $\E_y d^2$.
The upper bound $F(0)+tF'(0)+Kt^2/2$ is nonnegative for every real $t$,
so $|F'(0)|\le\sqrt{2KF(0)}$. Hence
$\sqrt{F(1)}\le\sqrt{F(0)}+\sqrt{K/2}$. The triangle inequality in
$L_2$ over maps and~\eqref{eq:heavy} give
\[
 \sqrt{\Delta_p(P)}\le
 \sqrt{ph/2}\,e^{pD}+\sqrt{(p-1)/2}\,(5/4)D.
\]
Replacing $p-1$ by $p$ proves~\eqref{eq:sharp}.
\end{proof}

\begin{proof}[Proof of the binary upper bound in Theorem~\ref{thm:main}]
If $ph\le1/16$, then $pD=p^{1/p}(ph)^{1-1/p}\le(3/2)\sqrt{ph}
\le3/8$. Here $p^{1/p}\le3/2$ for integers $p\ge2$, by induction.
Using $e^{3/8}<3/2$ in~\eqref{eq:sharp} gives
$\Delta_p(P)\le4ph$. The asserted gap implies $ph\le\eps/4\le1/16$.
\end{proof}

\pa{An integer gap independent of the dimensions}
At $p=128$ and $h=1/8192$, we have $h^{-1/128}\le9/8$ and
$\sqrt h<1/90$. Thus $128D\le9/512$, $e^{128D}\le512/503$ and
$(5/4)h^{1/2-1/128}\le1/64$. The right side of~\eqref{eq:sharp}
is nondecreasing in $h$, so for every gap of at least 13 bits,
\begin{equation}\label{eq:13}
 \Delta_{128}(P)\le\frac1{128}
 \left(\frac{512}{503}+\frac1{64}\right)^2<0.00835 .
\end{equation}

\section{Lower bounds from random supports}\label{sec:lower}

The lower bound uses only equal fiber sizes. First fix any balanced
map on a set of $q^n$ points with $N=q^m$ outputs. Draw $s$ independent
uniform input points, initially allowing repetitions. Their outputs are
independent uniform draws. Write $\lambda=s/N$, $X_y$ for the number
of draws in bucket $y$, and
\[
 W_y=(X_y/\lambda)^p,\qquad A=N^{-1}\sum_y W_y,\qquad
 M_p(\lambda)=\sum_{\pi}\lambda^{|\pi|-p},
\]
where $\pi$ runs over the partitions of $\{1,\ldots,p\}$ and $|\pi|$
counts blocks. Equivalently $M_p(\lambda)$ is the normalized $p$-th
moment of a Poisson variable of mean $\lambda$.

\begin{lemma}\label{lem:balls}
With the notation above,
\begin{align}
 \E A &\ge\left(1-\frac{\binom p2}{s}\right)M_p(\lambda),
 \label{eq:mean}\\
 \Var A &\le N^{-1}\exp\!\left(\lambda(e^{2p/\lambda}-1-2p/\lambda)\right).
 \label{eq:variance}
\end{align}
\end{lemma}
\begin{proof}
Write $(s)_j=s(s-1)\cdots(s-j+1)$. In the expansion of $X_y^p$,
group ordered choices of draw indices by their equality partition.
A partition with $j$ blocks contributes $(s)_j/N^j$ in expectation.
After normalization, its contribution is
$\lambda^{j-p}(s)_j/s^j$. The last factor is the chance that $j$
independent labels from $s$ possibilities are distinct, at least
$1-\binom p2/s$. This proves~\eqref{eq:mean}.

For distinct $y,z$, a pair of partitions with $i,j$ blocks requires
disjoint draw indices between the two buckets. Its contribution to
$\E X_y^p X_z^p$ is $(s)_{i+j}/N^{i+j}$, at most the corresponding
product $(s)_i(s)_j/N^{i+j}$. Thus the covariance is nonpositive.
Also $x^{2p}\le e^{2p(x-1)}$ for $x\ge0$, so the binomial generating
function gives
\[
 \E W_y^2\le e^{-2p}
 \left(1+\frac{e^{2p/\lambda}-1}{N}\right)^s
 \le\exp\!\left(\lambda(e^{2p/\lambda}-1-2p/\lambda)\right).
\]
Summing the variance and covariance terms gives~\eqref{eq:variance}.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
Fix $p,q$ and a sufficient gap $g$. Let $m$ tend to infinity, take
$s=\lceil q^g N\rceil$ and choose $n$ so that $q^n\ge s^2$.
Then $\lambda\to q^g$. The chance of distinct input points is greater
than $1/2$ by the union bound. Conditioning on distinctness converts
the list to a uniform random support of size $s$ and can increase any
failure probability by at most a factor of two.

For any $0<c<M_p(q^g)$, Lemma~\ref{lem:balls} and Chebyshev's inequality
give $\Prob(A<c)=o(1)$, also after conditioning. This holds uniformly
in the fixed balanced map, hence also for an independent uniform
surjection. On distinctness the uniform source on the sampled support
has entropy $\log_q s\ge m+g$ and $\norm{L_H}_p=A^{1/p}$.
For every fixed support, sufficiency bounds the expectation over
maps by $1+\eps$. Averaging also over supports yields
$1+\eps\ge (1-o(1))c^{1/p}$. Taking the limit and increasing $c$
to $M_p(q^g)$ proves $1+\eps\ge M_p(q^g)^{1/p}$.

Let $k=\lfloor(p+1)/3\rfloor\ge p/4$. Pair any $j$ of the first $k$
positions injectively with positions among the remaining $p-k$, leaving
all others single. There are at least $\binom kj(p/3)^j$ such partitions,
as $p-2k+1\ge p/3$. Their contributions give
\[
 M_p(\lambda)\ge (1+p/(3\lambda))^k.
\]
Thus $1+\eps\ge(1+p/(3q^g))^{1/4}$. Solving for $g$ gives the
claim, for every $\eps>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Equations~\eqref{eq:243} and~\eqref{eq:13} give the upper bounds.
For the converse take $n=512$, $m=244$, $s=2^{256}$ and $p=128$.
Here $\lambda=4096$. Count just the partitions with zero, one or two
disjoint pairs and all other blocks single. They give
\[
 M_{128}(4096)\ge 1+\frac{\binom{128}2}{4096}
             +\frac{3\binom{128}4}{4096^2}
 =\frac{2564797}{524288}.
\]
Consequently $\E A\ge(1-8128/s)2564797/524288>4.8$.
Using $e^{1/16}\le16/15$ in~\eqref{eq:variance} gives
$\Var A<e^{18}/N<2^{29}/N$. Conditional on distinct input points
the probability that $A<4$ is thus at most
\[
 2\frac{2^{29}}{2^{244}(4/5)^2}<\frac1{100}.
\]
The bound holds for every fixed surjection. Average over the map
and then fix one support for which $A\ge4$ on at least $99\%$ of
the maps. The source uniform on this support has $H_{128}=256$
bits. Since $\norm{L_H}_{128}\ge1$ always, and
$4^{1/128}>2021/2000$, its expected error exceeds
$(99/100)(2021/2000-1)>0.01$.

Thus a gap of 12 bits fails. Projecting a uniform surjection with
more than 244 output bits onto its first 244 coordinates gives a
uniform surjection by symmetry. Averaging over discarded coordinates
can only decrease the norm, so the same source fails at all longer
lengths as well.
\end{proof}

\section{Conclusion and Open Questions}

Random linear hashes lose only logarithmically many symbols in the
R\'enyi order at fixed error. The leading coefficient agrees with the
obstruction from a random support, which applies to every ensemble of
balanced maps.

Over fields larger than two, does a gap of
$\log_q(p/\eps)+O_q(1)$ suffice uniformly for small $\eps$?
The proof of~\eqref{eq:all} bounds a centered norm, whereas the binary
argument estimates the excess above one directly. Another question
is whether a substantially smaller family of linear maps can realize
the same loss with a shorter public seed.

\begingroup
\small
\setlength{\parskip}{0pt}

\endgroup
\clearpage

\appendix
\section{Formal verification}\label{sec:lean}
\raggedright
\setlength{\parindent}{1.3em}

The \href{https://github.com/guyz/papers/tree/main/2026/linear-hashing}{companion repository}
contains Lean 4.36.0 sources, the pinned Mathlib revision and instructions
for replay. The results below are separate from the written proofs.
No formal result assumes the truth of a hashing conjecture.

\pa{Binary upper bound}
\texttt{Threshold.at243} assumes a finite abelian group $G$ of size
$2^{512}$ with $x+x=0$, a nonnegative mass function $P$ of sum one
and $\sum_xP(x)^{128}\le2^{-127\cdot256}$. It proves the upper bound
$1/120$ for the expected excess norm under \texttt{Binary.draw}.
Starting from $\{0\}$ with array $2^{243}P$, each of 269 steps averages
over vectors $v$ outside the current span $S$, replaces $S$ by
$S\cup(S+v)$ and replaces $f(x)$ by $f(x)+f(x+v)$. The terminal norm
uses uniform measure on $G$. Each coset sum is repeated equally often,
so it has the output norm. The equal-basis count identifying this sampler
with the uniform kernel law is given in Section~\ref{sec:binary}.

\texttt{Binary.run\_bound} proves the iterated potential estimate for
positive integer order, a nonnegative array constant on translates by
$S$, and $r$ steps with $2^r|S|\le|G|$ and $2^r\E f=1$.
It uses \texttt{Binary.log\_step}, the power mean inequality in Mathlib
and \texttt{Potential.norm\_to\_log}. The finite calculation invokes
\texttt{Threshold.second\_moment}, \texttt{Threshold.cap} and
\texttt{Threshold.exp\_small}, the last using Mathlib's
\texttt{Real.exp\_bound'}.

\pa{General fields}
\texttt{Bucket.sparse\_anchor} and \texttt{Bucket.sparse\_weighted}
prove the anchored count estimate and the sum of powers bound in
Lemma~\ref{lem:sparse}. The law on subspaces must be invariant under
linear automorphisms and supported on subspaces of index $N$.
Labels must identify exactly the cosets. The cardinality hypothesis is
$q^j|A|\le Nu$ for each $0\le j<r$, with $r=p-1$ and $u=q^{-2}$
in the application. The proof uses \texttt{Bucket.stepBound} to
bound the cost of extending a span.

\texttt{Sampling.hit\_half} gives the hitting probability from the two
intersection moments. \texttt{Sampling.from\_hits} proves the passage
from indicators to arbitrary nonnegative functions under a weighted
hitting inequality, using Mathlib's finite Minkowski inequality.
\texttt{Potential.finite\_threshold} and
\texttt{Potential.finite\_support\_constants} check rational comparisons
in the binary example.

\pa{Binary lower bound}
\texttt{Lower.at244} assumes nonnegative weights on lists and maps,
map weights summing to one, and admissible lists of mass at least $1/2$
with norm at least one. For each map it assumes a number $M\ge24/5$
with $\E(A-M)^2\le2^{29}/2^{244}$ over lists, where $A$ is the
128th power of the norm. It proves that some admissible list has
expected norm excess above $1/100$ by averaging a quadratic lower
bound from \texttt{Lower.point}. The integer check in
\texttt{checks/occupancy.py} evaluates the moments using Stirling numbers.

The written proofs supply the affine incidence laws, the application
of Lund's theorem, the level-set integral, the perturbation argument
and the occupancy estimates, including the asymptotic lower bound.
\end{document}